\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}

\newcommand{\Z}{\mathbb Z}

\newcommand{\m}{\mathfrak m}

\newcommand{\h}{\mathfrak h}
\newcommand{\slg}{\mathrm{SL}}
\newcommand{\Ad}{\mathrm{Ad}}
\newcommand{\vol}{\operatorname{vol}}

\hypersetup{colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,pdfauthor={Akram Younso (project director) and OpenAI Codex},pdftitle={Rigidity from Thin Orbit Averages on the Circle and Spaces of Lattices}}
\title{Rigidity from Thin Orbit Averages on the Circle and Spaces of Lattices}
\author{Akram Younso\\{\small Project director and contact}\\
{\small\href{mailto:AkramYounso@protonmail.com}{AkramYounso@protonmail.com}}}
\date{\small OpenAI Codex agents developed the mathematics and prepared the manuscript.}
\begin{document}
\maketitle
\begin{abstract}
Two nearby points can be distinguished by observations taken at
times when their separation first becomes macroscopic. We show
that a thin set of such times suffices for rigidity in two settings.
For two independent integer multiplications of the circle, every
atomless invariant probability with joint spectral densities growing
at most as a subunit power of the logarithm near the
trivial character for each centered trigonometric test
is Lebesgue. A more general criterion tests only the mass of shrinking
spectral rectangles and allows singular spectra. For every point
outside a countable set, some limit of the prescribed strip averages
contains at least half Lebesgue measure. In the opposite direction we locate large fluctuations
on logarithmically thick strips at almost every point of any
hypothetical singular atomless example.
For a full diagonal action on a space of lattices, complete convergence
of wall averages forces homogeneity. In dimension three it forces
a compact diagonal orbit or Haar measure.
\end{abstract}

\section{The separation argument}
Let $W_j$ be probability weights on a family of maps $T^a$ and write
$M_j f(x)=\int f(T^a x)\,dW_j(a)$. Suppose for a fixed finite set
of continuous functions and target means $c_f$ that two points at
distances in $[r_{j+1},r_j]$ cannot both satisfy
\[
             |M_j f-c_f|<\epsilon \quad\text{for all tests}.
\]
Assume $r_j\downarrow0$ and the space is separable. The points passing
all sufficiently late tests form a countable set. Indeed at each
fixed starting index they form a separated set. Thus every atomless
law sees infinitely many failures almost surely. With invariant laws
we can test for this obstruction by integrating over starting points.
In particular, summable deviation probabilities would give a contradiction.

We use two versions. On the circle the sampling makes the \emph{difference}
nearly uniform although either marginal may be singular. On a Lie
quotient the sampling makes the relative displacement nearly constant.
There the tests separate points transverse to the group preserving
the proposed mean. Chen \cite{chen} also studies simultaneous visits of close points,
obtaining upper R\'enyi dimension bounds for the invariant measure
on the circle. Our spectral test instead measures the joint action
on Fourier tests, and our pointwise conclusion concerns limits of
weighted orbit measures. The times in both arguments move away from the
origin too fast for a direct appeal to the usual pointwise theorem
for tempered averaging sets.

\section{The circle}
Let $p,q\ge2$ be multiplicatively independent integers, put
$P=\log p$, $Q=\log q$, and let $T^{a,b}x=p^a q^b x$ on
$\T=\R/\Z$ for $a,b\in\Z_{\ge0}$. Write $\lambda$ for length
probability on $\T$.

\begin{theorem}\label{spec}
Let $\mu$ be an atomless common invariant probability. For each
trigonometric polynomial $f$ center it by subtracting $\mu f$.
Suppose the joint spectral measure of every such centered test has
a density on a neighborhood of zero in $\T^2$ bounded by
$C_g(1+\log(1/|\theta|))^{\beta_g}$, where $0\le\beta_g<1$
and the neighborhood, exponent and constant may depend on the test. Then $\mu=\lambda$.
\end{theorem}

For precision, the spectral measure $\sigma_g$ of $g$ here is given by
\[
 \left\|\sum_{a,b} c_{ab} g\circ T^{a,b}\right\|_{L^2(\mu)}^2
  =\int_{\T^2}\left|\sum_{a,b} c_{ab}
       \exp(2\pi i(a\theta_1+b\theta_2))\right|^2\,d\sigma_g(\theta).
\]
Use finite sums with nonnegative indices. Inner products depend only
on the difference of indices by invariance. The resulting function
on $\Z^2$ is positive definite by shifting any finite list into the
positive quadrant. This gives the measure by Herglotz's theorem.
No invertibility on the original circle is required.

\subsection{Separation on a logarithmic strip}
Choose nonnegative smooth probability densities $\phi,\psi$
supported in $(1/(4P),1/(2P))$ and $(0,1)$ respectively.
For $N$ large let $w=c\log N$ and define
\[
 W_N(a,b)=Z_N^{-1}\phi(a/N)\psi((aP+bQ-N)/w),
 \qquad Z_N=\sum_{a,b}\phi(a/N)\psi((aP+bQ-N)/w).
\]
All indices in the support are positive, and $Z_N\sim Nw/Q$
by ordinary one-dimensional Riemann sums twice.
Write $M_N$ for this average and $\|z\|_{\T}$ for distance to zero.

\begin{lemma}\label{spread}
For some $c>0$ depending only on $p,q$, the following holds. For
$e^{-N-w}\le\|z\|_{\T}\le e^{-N}$, the weights $W_N$ need not
spread $z$ over the circle. With the window placed just \emph{after}
the separation, the following uniform convergence holds:
\[
 e^{-N}\le \|z\|_{\T}\le e^{-N+w}
 \quad\Longrightarrow\quad
 \sum_{a,b} W_N(a,b)\,\delta_{T^{a,b}z}\ \longrightarrow\ \lambda
\]
in the weak topology.
\end{lemma}
\begin{proof}
The linear forms estimate of Baker and W\"ustholz \cite{BW} gives
$\|kP/Q\|_{\T}\ge Ck^{-D}$ for $k\ge1$ with $C,D>0$.
Consequently the points $aP/Q-N/Q$ with weights proportional
to $\phi(a/N)$ have interval discrepancy $O(N^{-\rho})$
for some $\rho>0$. Indeed the geometric sum and summation by parts
bound their normalized frequency $k$ coefficient by $C'k^D/N$.
The Erd\H{o}s--Tur\'an inequality with cutoff
$\lfloor N^{1/(D+1)}\rfloor$ suffices.

For a fixed nonzero integer $h$ write $z$ by its signed short
representative and $D_0=e^N z$. The sum in $b$ at a given $a$
is the periodization, of period $Q$, of
\[
             F(s)=\psi(s/w)\exp(2\pi i h D_0 e^s)
\]
evaluated at $aP-N$. Its variation in a period is bounded by
$\int |F'|\le C_h(1+e^{2w})$ since $1\le |D_0|\le e^w$.
Discrepancy and integration by parts replace that periodization
by $Q^{-1}\int F$ with error $o(1)$ for $2c<\rho$.
The integral is $O_h(1)$ by integration by parts in the exponential
phase, whose derivative has magnitude at least $2\pi |h|e^s$.
Division by the normalizing factor of order $w$ in the $b$ variable
proves the asserted convergence by trigonometric approximation.
For the earlier placement take $z=e^{-N-w}$, so on the support of
$\psi$ the images tend uniformly to zero.
\end{proof}

Set $N_{j+1}=N_j+(c/2)\log N_j$ starting sufficiently far out.
Then the intervals of log distances $[N_j-c\log N_j,N_j]$
cover a terminal half-line. Also $N_j\asymp j\log j$, for instance
by integrating $1/\log x$ between successive terms.
We will use
\begin{equation}\label{sum}
       \sum_j 1/(N_j w_j)<\infty,\qquad w_j=c\log N_j .
\end{equation}

\begin{proposition}\label{bad}
Let $K$ be compact with $\lambda(K-K)=0$. Given $\eta>0$ there
is a trigonometric polynomial $f$ taking values in $[0,1]$ with
$f>1-\eta$ on $K$ such that outside a countable set of $x$,
\[
                    \liminf_j M_{N_j}f(x)\le 1/2+\eta .
\]
\end{proposition}
\begin{proof}
Choose an open neighborhood $O$ of $K$ with
$\lambda(\overline O-\overline O)<\eta/2$. This follows by taking
shrinking metric neighborhoods. Choose a continuous cutoff in
$[0,1]$ equal to one on $K$ and zero off $O$, and approximate
uniformly within $\eta/4$ by a Fej\'er mean $f$.
Then $f(v)+f(v')\le1+\eta/2+\mathbf 1_{\overline O-\overline O}(v-v')$.
By Lemma~\ref{spread} and the closed-set upper bound (or a continuous
majorant), $M_{N_j} f(x)+M_{N_j}f(y)\le1+\eta+o(1)$ for pairs
in the tested distance interval. Apply Section 1 to the one-sided
test $M_{N_j}f>1/2+\eta$.
\end{proof}

\subsection{Using only local spectral information}
We can dispense with a density altogether. For a fixed $A>0$ define
$R_j(A)$ by the inequalities in the centered representatives of the torus
\[
 |\theta_1-(P/Q)\theta_2|\le A/N_j,\qquad
 |\theta_2|\le A/w_j.
\]
\begin{theorem}\label{rect}
The conclusion of Theorem~\ref{spec} holds if, for each centered
trigonometric test $g$ and each fixed positive integer $A$,
$\sum_j\sigma_g(R_j(A))<\infty$.
\end{theorem}
\begin{proof}
Fix $g$ and a desired error $\epsilon>0$. Use the coordinates
$u=a/N$, $v=(aP+bQ-N)/w$ and put $F(u,v)=\phi(u)\psi(v)$.
Choose a Schwartz function $G$ with smooth compactly supported
Fourier transform and $\|F-G\|_1<\delta$, for $\delta$ to be chosen.
For instance truncate $\widehat F$ by smooth dilated cutoffs,
which gives convergence in Schwartz space.
On all of $\Z^2$ put $V(a,b)=QG(u,v)/(Nw)$. Then
\[
 \|V-W_N\|_1\le\delta+o(1),\qquad \|V\|_1\le1+\delta+o(1).
\]
Indeed the image lattice cells have area $Q/(Nw)$ and diameter
$O(1/w+1/N)$, so the Riemann sums converge on compact sets and
the tails are uniformly controlled by rapid decay. Use also
$Z_N\sim Nw/Q$.

By Poisson summation the Fourier series of $V$ is supported on
$R_j(A)$ at $N=N_j$ for some fixed $A$ and all large $j$.
Explicitly, the continuous transform of the rescaled function is,
up to phase, $\widehat G(N(\theta_1-P\theta_2/Q),w\theta_2/Q)$.
Its integer translates periodize the transform, and for large $j$
only the central copy meets the centered fundamental square.

Negative indices pose no problem. Truncate $V$ to any finite box
containing the support of $W_N$, and shift both arrays by a common
integer pair into the positive quadrant. Invariance leaves the
distribution of the $W_N$ average unchanged. The two averages differ
uniformly by at most $(\delta+o(1))\|g\|_\infty$, less than
$\epsilon/2$ for small enough $\delta$. The spectral identity and
Chebyshev's inequality bound the probability of a $W_N$ deviation
above $\epsilon$ by $4/\epsilon^2$ times the squared spectral norm
of the truncated multiplier. The shift contributes only a phase.
Let the box increase for this fixed $N$. Absolute summability gives
uniform convergence of the unshifted multipliers. The probability
is therefore at most $4(1+\delta+o(1))^2\sigma_g(R_j(A))/\epsilon^2$.
Borel--Cantelli, first at countably many tolerances, proves convergence.
A countable dense family of trigonometric polynomials then gives
weak convergence almost surely to $\mu$.

The limiting law is jointly ergodic. Indeed a nontrivial common
invariant set would see the same almost sure limits, while the
conditional law on the set is again invariant. Integrating the
averages there would identify that law with $\mu$.
By Rudolph--Johnson \cite{Rud,Joh}, unless $\mu=\lambda$ the
entropy of multiplication by $p$ is zero. In this case there is a
compact $K$ of measure above $9/10$ with $\lambda(K-K)=0$.
To see this use the stationary base-$p$ digit process. Its
Shannon--McMillan--Breiman information per digit tends to zero
almost surely, even without separate ergodicity, since its limit
is nonnegative with integral zero. For all sufficiently large $k$
on a set of measure above $9/10$ every occupied length-$k$ cylinder
has measure at least $p^{-k/4}$. Take a compact subset still of
measure above $9/10$ by choosing the initial set slightly larger.
Its difference set is covered by at most $p^{k/2}$ intervals of
length $2p^{-k}$. Proposition~\ref{bad} with $\eta=1/10$ now
contradicts convergence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{spec}]
The rectangle has area $4A^2/(N_j w_j)$ for large $j$. Outside
$|\theta|\le N_j^{-2}$ the density bound costs at most
$O_g((1+\log N_j)^{\beta_g})$ there. Inside the disk polar integration
costs $O_g(N_j^{-4}(1+\log N_j)^{\beta_g})$ in total.
Summability follows from $\sum_{j\ge2}1/(j(\log j)^{2-\beta_g})<\infty$.
Apply Theorem~\ref{rect}. The same reasoning permits a density bounded
near zero by $C_g L/(\log(2+L))^{1+\eta}$ for $\eta>0$ and
$L=1+\log(1/|\theta|)$, by the iterated logarithm test.
\end{proof}

\subsection{An unconditional consequence for individual orbits}
\begin{theorem}\label{half}
For all but countably many $x\in\T$ some subsequential limit of
$\sum W_{N_j}(a,b)\delta_{T^{a,b}x}$ dominates $\frac12\lambda$.
The subsequence can depend on $x$.
\end{theorem}
\begin{proof}
Every such limit is invariant under both maps, since translating
the weights by either generator costs $o(1)$ in $\ell^1$.
For any invariant law $\rho$ write
$\rho=c_\rho\lambda+(1-c_\rho)\rho_0$ with maximal $c_\rho$.
When the remainder is present it has zero entropy for $T^{1,0}$,
by ergodic decomposition and Rudolph--Johnson
(also \cite[Theorem 1.1]{Zhao}). The cylinder argument above gives
a countable union of compact sets of upper box dimension at most
$1/4$ carrying $\rho_0$.

If two invariant laws have a joining (even just a coupling) with
uniform difference, then
\begin{equation}\label{pair}
                        c_\rho+c_{\rho'}\ge1 .
\end{equation}
Indeed, if the sum is smaller, the coupling gives positive mass to
a product of two such countable unions. Its difference has length
zero by the same covering calculation.

Fix $x$ for which the conclusion fails and let $C_x$ denote the
compact family of all marginal limit laws. No two members of
$C_x$, allowing repetition, admit a coupling with uniform difference.
The relation of admitting such a coupling is closed by compactness
of the probabilities on the two-torus. There is therefore an open
neighborhood $O$ of $C_x$ whose closure squared misses this relation.
It can be chosen from the countable family of finite unions of
basic open balls in the space of laws. Eventually the orbit laws
at $x$ lie in $O$. Group all exceptional points by that choice and
a starting index. If a group had arbitrarily close distinct pairs,
choose for each pair a separating window with index tending to
infinity and take a limit of their joint orbit laws.
Lemma~\ref{spread} gives uniform difference and both marginals
belong to $\overline O$, a contradiction. Each group is finite.
\end{proof}
This conclusion is independent of an underlying probability measure.
For example it implies density of the two-parameter orbit outside
a countable set, a weaker topological conclusion than Furstenberg's
theorem for every irrational point. For a related single-generator density result under invariance by the other generator, see \cite{H}. The quantitative feature here
is the mass in subsequential averages in prescribed thin regions.
It gives no convergence of square averages or single-generator averages.

\section{Spaces of lattices}
Let $G=\slg_d(\R)$, $d\ge3$, let $\Gamma<G$ be discrete, and
let $A$ be the positive determinant-one diagonal group.
Identify its Lie algebra $\mathfrak a$ with the trace-zero
hyperplane with Euclidean norm. For each ordered pair $i\ne j$
let
\[
 \alpha(t)=t_i-t_j,\quad v_\alpha=(e_i-e_j)/2,\quad
 B_\alpha=\ker\alpha,\quad u_\alpha(s)=I+sE_{ij}.
\]
Thus $\alpha(v_\alpha)=1$. For any other root $\beta$,
$\beta(v_\alpha)\le1/2$. We use the notation $\exp(t)$ for the
diagonal with entries $e^{t_i}$. Fix $\xi=1/10$ and denote by
$D_{\alpha,n}$ the radius $\xi n$ ball in $B_\alpha$.
Set
\[
 L_{\alpha,n} f(x)=\frac{1}{\vol D_{\alpha,n}}
       \int_{D_{\alpha,n}} f(\exp b\, x)\,db .
\]

\begin{theorem}\label{lie}
Let $\nu$ be an $A$-invariant probability on $G/\Gamma$. Suppose
for a countable uniformly dense family in $C_0(G/\Gamma)$, every
root $\alpha$ and every $\epsilon>0$,
\begin{equation}\label{complete}
 \sum_{n\ge1}\nu\{|L_{\alpha,n} f-\nu f|>\epsilon\}<\infty .
\end{equation}
Then $\nu$ is the homogeneous probability on a closed finite-volume
orbit of the identity component $H$ of its stabilizer.
The group $H$ is a block diagonal group, with positive block
determinants of product one, after a permutation of coordinates.
If $d=3$ then $\nu$ is Haar on $G/\Gamma$ or the probability on
a compact $A$-orbit.
\end{theorem}
The hypothesis is the complete convergence of ordinary centered
wall averages. The proof uses it on \emph{moving} balls. We can
replace \eqref{complete} by almost sure convergence on those balls.

\begin{proof}
The stabilizer is closed by continuity of the action on probabilities.
Its Lie algebra contains $\mathfrak a$, and is invariant under
$\Ad(A)$, hence is the sum of $\mathfrak a$ and some of the lines
$\R E_{ij}$. This follows also by diagonalizing the adjoint of
one generic diagonal element. Denote the direct sum of the missing
lines by $\m$. If none are missing the conclusion is immediate.

Invariance and \eqref{complete} imply by Borel--Cantelli that on a
common conull set $F$,
\[
   L_{\alpha,n}f(\exp(n v_\alpha)x)\longrightarrow \nu f
                 \qquad\text{for all }\alpha,\ f\in C_0 .
\]
This is weak convergence of probabilities, since the limit has mass
one. The action of each wall is ergodic by \eqref{complete}, by
integrating ordinary averages on any invariant set. In particular
$A$ is ergodic.

We claim that $\nu$ is concentrated on one $H$-orbit.
Take a small flow box with coordinates
$(h,Z)\mapsto h\exp(Z)x_0$, $h$ near identity in $H$, $Z$ near
zero in $\m$. Locally $\nu$ is the product of left Haar in $h$
and a transverse measure. Indeed left translation on the first
coordinate preserves the measure on overlapping subboxes. Restrict
the transverse variable to each Borel subset and apply local Haar
uniqueness in the first coordinate, then use rectangles.
After shrinking the box the log displacement between
$x=h\exp(Z)x_0$ and $y=h\exp(Z')x_0$ satisfies
\[
 R=\log(h\exp(Z')\exp(-Z)h^{-1}),\qquad
 |R-(Z'-Z)|\le \tfrac14|Z'-Z| .
\]
This follows from the derivative in $Z'$ at the origin and
continuity, with Hilbert--Schmidt norm. In particular some missing
entry of $R$ has magnitude at least $c_d |R|$.

For almost every $h$ the transversal slice of $F$ has full
transverse measure. If such a slice has arbitrarily close distinct
points, take pairs $x_k,y_k$ as above with $R_k\to0$, fixing the
same missing entry $ij$ after extraction. Take integers
$n_k=\lceil-\log|(R_k)_{ij}|\rceil$ and pass to
$e^{n_k}(R_k)_{ij}\to s$, $1\le |s|\le e$.
Uniformly for $b\in D_{\alpha,n_k}$, with $\alpha$ the chosen root,
\[
  \Ad(\exp(n_k v_\alpha+b))R_k\longrightarrow sE_{ij}.
\]
In fact all other off-diagonal entries are bounded by
$C_d e^{-n_k}\exp((1/2+\sqrt2\,\xi)n_k)$ and the diagonal tends
to zero. Hence the orbit laws of $y_k$ on these moving balls differ
by $o(1)$ in weak tests from the translates by $u_\alpha(s)$ of
the corresponding laws of $x_k$.

One must ensure convergence for the \emph{varying} points.
Exhaust a conull subset of the box by countably many Borel
pieces on each of which convergence is uniform for each member
of the countable test family, by Egorov (metrize the countable
product of the bounded test values). Apply the slice argument
separately within each piece. On a given piece the two limits
are both $\nu$. Translation by near-constant group elements
changes a $C_0$ test uniformly by $o(1)$ by norm continuity.
This would imply $u_\alpha(s)_*\nu=\nu$. Conjugating by $A$
and taking inverses gives the entire root group in $H$, a
contradiction. Thus for almost every fixed $h$ each piece has a
separated, hence countable, slice. The transverse measure is atomic.
Countably many boxes cover the space, so countably many $H$-orbits
carry $\nu$. They are Borel by the injective Borel parametrization
$H/H_x\to G/\Gamma$. Ergodicity gives just one orbit of full mass.

Pulling the probability back to $H/H_x$ proves $H_x$ is a lattice.
For completeness, if $h_kx$ approaches an ambient limit, every
neighborhood $U$ of the identity with compact closure in $H$
satisfies $\nu(Uh_kx)>0$ but this alone need not be uniform.
To see closedness directly choose representatives $g_k$ of $h_kx$
in a common compact subset of $G$. Then $g_k\Gamma g_k^{-1}$
avoid a common punctured neighborhood of identity. For small fixed
$U$, the map $u\mapsto u h_kx$ is injective on $U$ for every $k$.
The masses are the same positive constant by unimodularity of $H$
(it has a lattice) and the quotient integral formula.
If $h_kH_x$ escaped all compact sets we could pick disjoint such
patches, which is impossible. A subsequence therefore has an
intrinsic limit, proving closedness.

View the entries in $\h$ as directed edges. Closure under brackets
makes reachability transitive for distinct endpoints. Unimodularity
forces the indegree and outdegree of each vertex to agree by taking
the trace of $\operatorname{ad}(t)$ for $t\in\mathfrak a$.
The directed graph of strongly connected components therefore has
no edges (remove sources). Each component gives a full block,
as claimed.

When $d=3$ the only additional case is a two-by-two block and
a singleton. The wall of the internal root then acts centrally
on $H/H_x$. Its ergodicity gives a dense orbit, because the
homogeneous probability has full support. Centrality implies that
the product of the wall group and $H_x$ is dense in $H$. This
product normalizes $H_x$, so by closedness the discrete subgroup
$H_x$ is normal in connected $H$ and hence central. This contradicts
finite volume, since the quotient maps onto the noncompact
projective special linear group of the two-by-two block. Finally
a lattice in $A$ is cocompact.
\end{proof}

\subsection{Rates and an obstruction in rank two}
For $d\ge4$ it suffices, for a dense family of centered tests, to have
on every wall
\[
  \left|\int g(\exp(b)x)\overline{g(x)}\,d\nu(x)\right|
                      \le C_g (1+|b|)^{-1-\eta_g},
                    \qquad \eta_g>0 .
\]
Indeed the second moment is bounded by the integral of the right
side on the doubled ball divided by the ball volume. In dimension
$d-2\ge2$ these estimates are summable over $n$, including the
possible logarithm when the decay exponent equals $d-2$.

For $d=3$ consider a compact invariant set $Y$ containing no
compact $A$-orbit in $\slg_3(\R)/\slg_3(\Z)$. For every invariant
probability on $Y$ and every countable uniformly dense family of
compact continuous tests there is a wall, a test $f$, and
$\epsilon>0$ with
\[
       \sum_n \nu\{|L_{\alpha,n}f-\nu f|>\epsilon\}=\infty .
\]
In particular a fourth moment $O_f(n^{-1-\eta_f})$ for all these
tests and walls is impossible. The space of lattices is noncompact,
so its Haar probability cannot be supported on $Y$.
In this dimension even integrable pair correlations give in
general only an $O(1/n)$ second moment by the preceding calculation.
The obstruction concerns the tails at a fixed positive threshold.
A stronger pointwise version follows if $Y$ is minimal for $A$
and each wall has only one invariant probability on $Y$: uniform
convergence of ordinary wall averages on $Y$ follows by compactness
and invariance of all limit laws, which is already enough.
Compare the minimal-set criteria in \cite{AW}.

\section{What has to be overcome}
In the circle problem, a singular atomless common invariant
probability would have zero entropy and carry mass arbitrarily
near one on compact sets with null difference set. The test in
Proposition~\ref{bad} then has large downward deviations infinitely
often, and its centered spectral measure must fail the stated logarithmic
density condition in every neighborhood of zero. Indeed the
localized proof uses only this one test for such a probability.
A mixture with a length component should first be restricted to
its singular part. The conclusion about individual orbits in
Theorem~\ref{half} does not require the spectral condition.

The obstruction on lattices concerns atypical behavior along
walls, even when the full diagonal action is ergodic.
Qualitative convergence in probability permits rare bad starting
points at each scale. Selecting pairs at the first scale where
they disagree can concentrate the starting law on precisely those
sets. This is the difficulty in dropping the hypotheses, both here
and for integer multiplications.

\clearpage\paragraph{Verification files.}
The \href{https://github.com/Aky-lab/thin-orbit-rigidity/tree/v1.0}{versioned repository}
includes Lean checks of selected steps. These do not formalize the full proof.
\section*{Research support}
We welcome support from AI research laboratories for model access
and computing time to extend this research and its formal verification.

\end{document}